\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\FF}{\mathbb{F}}

\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\newcommand{\Ssum}{\mathcal S}

\newcommand{\dif}{\mathop{\Delta}}
\begin{document}
\title[The Varchenko--Zudilin congruence and digit interchanges]{The Varchenko--Zudilin congruence and the lattice of weighted digit interchanges}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}
\dedicatory{Research manuscript}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={The Varchenko–Zudilin congruence and the lattice of weighted digit interchanges}}
\date{1 January 2027}
\begin{abstract}
We prove Conjecture~7.1 of Varchenko and Zudilin on symmetrised
binomial squares. For an odd prime $p$, a nonzero repeated upper
digit $c$ and the $e$-th power, the best uniform exponent for $s$
interchanges is $s+1+v_p(e)$. For $1\le c\le p-2$ and
$p\nmid e$, attaining the full
bound with a fixed nonempty subset requires all $2^s$ indexed choices.
We determine the integral lattice governing arbitrary weights by
a finite calculation and give explicit exponents at small and large
$v_p(e)$. At intermediate powers even the unit part of $e$ can
change the lattice. For individual inputs we give a finite linear
representation at every fixed precision and count the sharp cases
for ternary squares.
\end{abstract}
\maketitle
\enlargethispage{3pt}
\tableofcontents

\section{The congruence and its weighted form}\label{dig:opening}
Conjecture~7.1 of Varchenko and Zudilin \cite[\S7.1, p.~28 of the preprint]{R7VZ} prescribes
the lower digits of two binomial squares up to interchanges at
each position. Its conclusion concerns the sum over these particular
interchanges. Carrying in base $p$ can identify different lists of
digit pairs in a generating polynomial. We keep the positions
separate throughout. The proof also identifies how much precision
each interchange contributes and what is lost when choices are omitted.

\subsection{Indexed choices}
Let $p$ be an odd prime. A digit belongs to $\{0,\ldots,p-1\}$.
Fix an upper digit $c$ and a positive integer $e$.
Write $v_p$ for the valuation normalised by $v_p(p)=1$ and set $\nu=v_p(e)$.
Write a word $w$ of length $n$ in increasing order of significance,
put $[w]_p=\sum_{j=0}^{n-1}w_jp^j$, and set
\[
 B(w)=\binom{c(p^n-1)/(p-1)}{[w]_p}^{\!e},\qquad B(\varnothing)=1.
\]
A lower entry larger than the upper entry gives zero.
Fix end digits $a,b$ and $s\ge0$ ordered pairs of digits $(d_i,f_i)$.
For $x\in E=\FF_2^s$ interchange the members of pair $i$ when $x_i=1$.
Read the two resulting words $k,k'$ in order from $i=1$ to $i=s$.
Parentheses denote concatenation. Define
\[
 A(x)=B(a,k,b)B(k')-B(a,k)B(k',b),\qquad
 \Ssum=\sum_{x\in E}A(x).
\]
All $2^s$ choices count, even when some $d_i=f_i$.
We use $v_p(0)=+\infty$.

\begin{maintheorem}[Sharp symmetrisation]\label{dig:A}
For every input, $v_p(\Ssum)\ge s+1+\nu$. For $1\le c\le p-1$
equality occurs for some input using only zero and one as lower
digits. In particular $c=(p-1)/2$, $e=2$ gives Conjecture~7.1
of \cite{R7VZ} with best possible exponent $s+1$.
More precisely their pair $k^{(i)}$ is $(d_i,f_i)$, and their
symmetrised integer $B(a,b;k)$ is our $\Ssum$, including the
multiplicities when paired digits coincide.

For $1\le c\le p-2$ and $p\nmid e$, the smallest nonzero number
of indexed choices in a fixed subset guaranteeing divisibility by
$p^j$ for every input is $2^{j-1}$, for $1\le j\le s+1$.
\end{maintheorem}

\subsection{The character exponents}
For $\lambda\in E$ let $\chi_\lambda(x)=(-1)^{\lambda\cdot x}$,
$S_\lambda=\sum_x\chi_\lambda(x)A(x)$ and
$m_\lambda(e,c)=\min_{\rm inputs} v_p(S_\lambda)$.
The cut signs, read from left to right, are
\[
 q_i=-(-1)^{\sum_{j=i+1}^s\lambda_j},\qquad 0\le i\le s.
\]
Let $r_\lambda$ count minus signs and $u_\lambda$ count their
maximal consecutive runs. The final sign is negative. Mark all
positions $j$ with $\lambda_j=1$ and the terminal position $T=s+1$.
Add position zero if necessary to make the number of marks even.
Write $i$ for the first mark and $R$ for the set of marks strictly
between $i$ and $T$. With $n=|R|$ define
\[
 d=T-i+\sum_{j\in R}(j-i)+v_p(n!)-\eta,\quad
 \eta=\begin{cases}
  1+v_p(n),&i=0,\ n>0,\ p-1\mid n,\\
  0,&\text{otherwise}.
 \end{cases}
\]

\begin{maintheorem}[The lattice of arrays]\label{dig:B}
The $\ZZ_p$-span of the arrays $A$ for all inputs is
\[
 \bigoplus_{\lambda\in E} p^{m_\lambda(e,c)}\ZZ_p\,\chi_\lambda,
 \qquad p^\infty\ZZ_p=0 .
\]
For each character the exponent truncated at $k$ can be found
in polynomial time in $p,s,k,\log(1+e)$, and a finite cutoff
determines the full exponent. Suppose further that $1\le c\le p-2$.
Then
\begin{align*}
 m_\lambda(e,c)&=r_\lambda+\nu u_\lambda &&(\nu\le3),\\
 m_\lambda(e,c)&=\nu+d &&(\nu>d-r_\lambda).
\end{align*}
For two minus runs,
$m_\lambda(e,c)=\min(2\nu+r_\lambda,\nu+d)$
unless $c=1$ and $\nu=d-r_\lambda$. In that case
\cref{wel:tiecriterion} decides when the minimum increases.
The unit part of $e$ can matter. For $p=3$, $c=1$, $\lambda=(1,1,1)$ one has
$m_\lambda(81,1)=10$ and $m_\lambda(162,1)=11$.
\end{maintheorem}

For example, for $\lambda=(1,1,1)$ the signs are $+,-,+,-$.
The two candidate valuations are $2+2\nu$ and $6+\nu$ respectively.
At $\nu=4$ the candidate valuations agree, and cancellation
raises the actual minimum for one of the two exponents.
For arbitrary fixed integral weights the minimum follows by pairing
with this lattice, as in \eqref{vten:formula} below.

\subsection*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[font=\footnotesize,nd/.style={draw=black!65,rounded corners=2pt,align=center,inner sep=4pt,text width=38mm,minimum height=11mm},edge/.style={-{Stealth[length=4pt]},black!70}]
\node[nd] (g) at (0,0) {Ghost terms\\and common cuts};
\node[nd,fill=black!4] (a) at (5,0) {Sharp symmetrisation\\\cref{dig:A}};
\node[nd] (t) at (10,0) {Digit transfers\\and cut signs};
\node[nd] (d) at (0,-1.65) {Mixed differences\\and unit factorials};
\node[nd,fill=black!4] (l) at (5,-1.65) {Character lattice\\\cref{dig:B}};
\node[nd] (p) at (10,-1.65) {Polynomial states\\at fixed precision};
\draw[edge](g)--(a);\draw[edge](t)--(a);\draw[edge](t)--(p);
\draw[edge](d)--(l);\draw[edge](p)--(l);\draw[edge](t.south west)--(l.north east);
\end{tikzpicture}
\end{center}
The ghost expansion proves the original conjecture and a determinantal
extension directly. The digit transfers supply the extra $\nu$
and the optimal support bound. We then study higher precision,
separating the computation for one input from the determination
of the ideal generated by all inputs.

\section{Ghost terms and symmetrisation}\label{dig:ghost}
We use the ghost expansion of Mellit and Vlasenko \cite{R7MV}
in the form suitable for prescribed digits \cite{R7VZ}.
The first step is a lower bound on the cost of a block of digits.

\subsection{The ghost expansion}\label{ten:ghost}
For a polynomial $P$ over $\ZZ_p$ in the variables $x$, let
$R_0(P)=P$ and $R_j(P)=P^{p^j}-P(x^p)^{p^{j-1}}$ for $j\ge1$.
Here powers on the tuple $x$ are taken coordinatewise.
The first difference is divisible by $p$, and each further powering
raises the precision by at least one by the binomial theorem.
Thus $R_j(P)$ is divisible by $p^j$. Telescoping gives
\[
 P^{p^i}=\sum_{j=0}^i R_j(P)(x^{p^{i-j}}).
\]
A choice $j_i$ covers the cuts between consecutive positions in
$[i-j_i,i]$. At an uncovered cut after $r$ positions all later
exponents are divisible by $p^r$. A block of length $r$ with all
its interior cuts covered costs at least $r-1$ powers of $p$,
since the sum of the lengths of the covering intervals is at
least $r-1$.

\subsection{A common cut}\label{ss:VZ8}
We specialise $B(w)$ from \cref{dig:opening} to $c=(p-1)/2$
and $e=2$ in the next statement.

\begin{theorem}[Varchenko--Zudilin, Conjecture 7.1]\label{thm:VZ8}
For every $s\ge1$,
\begin{equation}\label{eq:VZ8}
 \sum_{\rm choices}
 \bigl(B(a,k,b)B(k')-B(a,k)B(k',b)\bigr)
                              \equiv0\pmod{p^{s+1}} .
\end{equation}
This exponent is optimal for every odd $p$ and every $s$.
The divisibility holds for every positive integral power in
place of the square and with any fixed upper digit $0\le c<p$
repeated in place of $(p-1)/2$.
\end{theorem}
\begin{proof}
For power $e$ use $F(x)=\prod_{j=1}^e(1+x_j)^c$. The function
of a word $d$ of length $r$ is the coefficient with exponent $[d]_p$ in every
variable in $\prod_{i=0}^{r-1} F^{p^i}$. Expand into ghosts as
in \cref{ten:ghost}. At any uncovered cut after $t$ digits the prefix
exponent in each variable lies between zero and
$c(1+p+\cdots+p^{t-1})\le p^t-1$. Since the suffix is divisible
in exponents by $p^t$, the prefix must give the exact first $t$
digits of the target, in every variable. Repeating at every such
cut gives the identity
\[
 B(d)=\sum_{d=d^{(1)}\cdots d^{(h)}}
             \prod_{i=1}^h b(d^{(i)}),\qquad
          b(w)\in p^{\operatorname{length}(w)-1}\ZZ_p .
\]
Here $B$ denotes also the generalised function, the blocks are
nonempty, and $b(w)$ is the coefficient for $w$ in the sum of
products covering all its internal cuts. The valuation follows
by counting these cuts. The empty decomposition has weight one.
This uses no nonvanishing assumption on the binomial coefficients.

Place $a$ at position zero, the paired digits at $1,\ldots,s$
and $b$ at $s+1$. Think of block endpoints as visited cuts, a cut
$t$ lying just before position $t$. Include the initial and final
cuts of each word. In a positive summand the decompositions run
from $0$ to $s+2$ and from $1$ to $s+1$. In a negative summand
they run from $0$ to $s+1$ and from $1$ to $s+2$. If they visit
a common cut $t$ in $1,\ldots,s+1$, exchange the tails at the
first such cut, toggling the choices at all paired positions
$i\ge t$. This is well defined also at the two ends, where one
tail or one prefix can be empty. The first common cut is
unchanged and a second exchange restores the indexed choices,
including choices of equal digits. This pairs terms of equal
weight and opposite sign.

In a remaining term each of these $s+1$ cuts is internal to at
least one block, costing one power of $p$. This proves the
congruence. For the original square take $a=1$, $b=0$ and all
pairs zero. The answer is
\[
 2^s\left(\left(\frac{p^{s+2}-1}{2}\right)^2
                -\left(\frac{p^{s+1}-1}{2}\right)^2\right)
 =2^{s-2}p^{s+1}(p-1)\bigl(p^{s+1}(p+1)-2\bigr),
\]
of valuation exactly $s+1$.
\end{proof}

\begin{remark}[A witness uniform in the power]\label{dig:witness}
For the same input, put $V=c(p^{s+1}-1)/(p-1)$ and $U=V+cp^{s+1}$.
Then $\Ssum=2^s(U^e-V^e)$ for every $e$, including when $s=0$.
For $1\le c<p$, both $U,V$ are units. Raising $U/V$ to the
prime-to-$p$ part of $e$ preserves the valuation $s+1$ of its
difference from one. Each subsequent $p$th power raises that
valuation by exactly one. Indeed, if $v_p(t)\ge1$ and $t\ne0$,
then in $(1+t)^p-1$ the linear term has valuation $1+v_p(t)$,
and all higher terms have strictly larger valuation as $p$ is odd.
Thus this one binary input gives valuation $s+1+\nu$ at every power.
For $c=0$ every summand vanishes because each product is the
indicator that all displayed digits are zero.
\end{remark}

\subsection{An interval determinant}
Here is a determinantal extension in which neither the upper
digits nor the lower targets need agree across the variables.
Fix positions $0,\ldots,L-1$, polynomials $F_i$ over $\ZZ_p$
in $e$ variables of degree at most $p-1$ in each variable,
and a distinct indeterminate $Y_{i,d}$ for each position and
each digit vector $d\in\{0,\ldots,p-1\}^e$. For $0\le u\le v\le L$
define
\[
 P_{uv}=\sum_{d_u,\ldots,d_{v-1}}
 \left[x^{\sum_{i=u}^{v-1}p^{i-u}d_i}\right]
 \prod_{i=u}^{v-1}F_i^{p^{i-u}}\ \prod_{i=u}^{v-1}Y_{i,d_i},
                  \qquad P_{uu}=1 .
\]
Put $P_{uv}=0$ if $u>v$. The variables remember positions even
when ordinary multiplication would merge different carries.

\begin{theorem}[Position-dependent interval minors]\label{thm:interval8}
Take distinct starts $u_1,\ldots,u_k$ and distinct ends
$v_1,\ldots,v_k$ in $[0,L]$. For $0\le t\le L$ set
$d(t)=\#\{i:u_i\le t\}-\#\{j:v_j<t\}$. Coefficientwise,
\[
 v_p\bigl(\det(P_{u_i v_j})\bigr)\ge
                      \sum_{t=0}^L(d(t)-1)_+ .
\]
\end{theorem}
\begin{proof}
Use the cuts $0,\ldots,L$ as vertices. For $i<j$ the edge
$i\to j$ carries the sum over labels on $[i,j)$ of the connected
block coefficient in the preceding proof, multiplied by the
corresponding $Y$-monomial. The argument by prefix bounds applies
coordinate by coordinate, since the degrees are still at most
$p-1$. With varying digits the block depends on its absolute
position, but is independent of both ends of a containing path.
Thus $P_{uv}$ is the path sum, allowing an empty path. The usual path cancellation \cite{GV8}
works also with empty paths. For a family with intersections
choose the first shared vertex and the two least start indices
visiting it. Exchange the tails of these two paths there. The
shared vertex and chosen indices are unchanged, the product of
edge weights is preserved and the endpoint permutation changes
sign. Only disjoint families remain. In any possible
family precisely $d(t)$ intervals contain cut $t$, including
their endpoints. At most one path can visit it. Each skipped
cut contributes one to the cost. If there are no families the
determinant vanishes.
\end{proof}

For starts $0,1$ and ends in the order $s+2,s+1$, take the
binomial digit above and extract the monomial prescribing the
outer digits and the unordered pair at each inner position,
using diagonal digit vectors. Multiplication by two for each
equal pair gives exactly \eqref{eq:VZ8}. No factorial division
is involved. More generally at position $i$ prescribe a multiset
of as many vectors as there are intervals through $[i,i+1)$.
That number depends only on the starts and ends. Multiplying the
coefficient by the product of the factorials of all multiplicities
yields the sum over all indexed permutations with determinant
signs. The estimate survives even when these factorials are
divisible by $p$.

\subsection{The first surviving digit in two coordinates}\label{ss:digit8}
The cancellation proves divisibility for each multiset. To decide
which multisets attain the bound one can replace the $2^s$ choices
by $s$ operations on a vector of length two. This also gives an
independent proof in the binomial case, including lower digits
which cause borrows.

Retain an odd prime $p$, a repeated upper digit $c$ and a positive
power $e$. Denote the generalised sum of \eqref{eq:VZ8} by
$\mathcal S$ with inner pairs $(d_i,f_i)$ ordered from low to high.
Work in $\FF_p$ with $H_j=\sum_{i=1}^j1/i$ for $0\le j<p$.
For each digit $d$ put $C_d=\binom cd^e$. Set
\[
 L_d=
 \begin{cases}
 eC_d(H_c-H_{c-d},\,H_{c-d}-H_d),&d\le c,\\
 (-1)^{d-c-1}c!(d-c-1)!(1,-1)/d!,&d>c,\ e=1,\\
 (0,0),&d>c,\ e>1 .
 \end{cases}
\]

\begin{theorem}[A linear test for exact precision]\label{thm:digit8}
Start with $L=L_a$. At each successive pair $(d,f)$ replace
$L=(X,Y)$ by
\[
                2C_d C_f L+(d-f)Y(C_f L_d-C_d L_f).
\]
With the final vector one has
\[
           p^{-(s+1)}\mathcal S\equiv C_b L\cdot(c,b)\pmod p .
\]
\end{theorem}
\begin{proof}
\emph{One initial digit.}
For an integer $z$ define a unit $P(z)$ by $P(0)=1$ and
$P(z)/P(z-1)=z$ for $p\nmid z$, and $1$ otherwise. For
$Z=(x,y)\in\ZZ^2$ put
\[
 U_d(Z)=\left(
 \frac{P(px+c)}{P(py+d)P(p(x-y)+c-d)}
                 \bigl(p(x-y)\bigr)^{\mathbf1_{d>c}}\right)^e ,
\]
where the last factor is omitted if $d\le c$. For nonnegative
$x,y$,
\[
            \binom{px+c}{py+d}^e=U_d(Z)\binom xy^e .
\]
Indeed removing the multiples of $p$ from the factorials gives
the stated ratio, including the extra $p(x-y)$ when borrowing.
At $y=x$ and $d>c$ the extra factor is zero. At $y>x$ both
binomials vanish.

For all $Z,W\in\ZZ^2$ and $h\ge0$,
\begin{equation}\label{eq:local8}
 U_d(Z)\equiv C_d\bmod p,\quad
 U_d(Z+p^hW)-U_d(Z)
       \equiv p^{h+1} L_d\cdot W\pmod {p^{h+2}} .
\end{equation}
To verify the precision, let $Q(j)=\prod_{i=1}^{p-1}(pj+i)$.
Its nonconstant coefficients are divisible by $p^2$, since
$H_{p-1}=0$ in $\FF_p$. Hence
$Q(j+p^h)\equiv Q(j)\bmod p^{h+2}$.
The product over $p^h$ consecutive blocks is independent of the
starting integer modulo $p^{h+2}$, by shifting by one block.
Consequently the ratio
$P(px)/(P(py)P(p(x-y)))$ is unchanged at that precision
under $Z\mapsto Z+p^hW$. Indeed the changes use signed numbers
of such products, with exponents summing to zero. Its residue
modulo $p$ is one. This argument does not require an individual
product over $p^h$ blocks to be one.

For $d\le c$ the remaining short products have logarithmic
increments $p^{h+1}$ times the respective harmonic sums, modulo
$p^{h+2}$, by expanding each unit factor to first order. For $d>c$
the negative short product in the denominator contributes
$\prod_{i=c-d+1}^{-1}(p(x-y)+i)$ in the numerator. Its residue is
$(-1)^{d-c-1}(d-c-1)!$. All these unit factors change only by
multiples of $p^{h+1}$. The extra factor $p(x-y)$ therefore
gives precisely the last two cases for $L_d$ after powering.
This proves \eqref{eq:local8}.

\emph{Propagation through a symmetric pair.}
Write $A_d Z=(c,d)+pZ$. Start with
$G(Z,Z')=(U_a(Z)-U_a(Z'))/p$. This integral-valued function
over $\ZZ_p$ on integer arguments is antisymmetric and satisfies
\begin{equation}\label{eq:diff8}
 G(Z+p^h W,Z'+p^h W')-G(Z,Z')
 \equiv p^h L\cdot(W-W')\pmod {p^{h+1}}
\end{equation}
with $L=L_a$. In particular $G(Z,Z')\equiv L\cdot(Z-Z')\bmod p$
by taking $h=0$ from the origin. For a pair $(d,f)$ form
\[
 \widetilde G(Z,Z')=\frac1p\sum_{(i,j)=(d,f),(f,d)}
     U_i(Z)U_j(Z')G(A_i Z,A_j Z').
\]
The two summands are counted with multiplicity. Their sum is
antisymmetric and zero modulo $p$, since the leading values of
$G$ are $(i-j)Y$. Thus $\widetilde G$ is integral.
In the increment of the numerator modulo $p^{h+2}$, the changes
of $G$ contribute $2C_d C_f p^{h+1}L\cdot(W-W')$ by
\eqref{eq:diff8} at $h+1$. Those of the other factors give
\[
 p^{h+1}(d-f)Y(C_f L_d-C_d L_f)\cdot(W-W')
\]
by \eqref{eq:local8}. Products of two increments vanish at this
precision. Dividing by $p$ proves \eqref{eq:diff8} with the updated
vector.

\emph{The endpoints.}
In the negative half of the symmetrised sum interchange the two
entire inner words. Extracting the lowest digit $a$ in the two
halves gives $pG$ evaluated on the respective upper and lower
integer pairs of the words $(k,b)$ and $k'$, times their binomial
powers. Removing the next two digits in both orders gives exactly
$p\widetilde G$ in place of $G$, with the shorter binomial powers.
After $s$ such steps the two arguments are $(c,b)$ and $(0,0)$,
and the remaining factor is $\binom cb^e$. This proves the formula.
\end{proof}

\begin{corollary}[The ternary case]\label{cor:ternary8}
For the square with $p=3$, the bound $s+1$ is attained exactly
when every displayed digit is zero or one and the sum of all
$2s+2$ digits is odd. In that case the first digit after division
is $(-1)^{s+1}$ modulo three. Exactly $2\cdot3^s$ configurations
with unordered inner pairs attain the bound.
\end{corollary}
\begin{proof}
Here $c=1$, $L_0=(0,-1)$ and $L_1=(-1,1)$. A digit two kills
the result wherever it occurs. Equal binary pairs negate the
vector. A mixed pair negates and interchanges the two indicated
vectors, by direct substitution. Finally
$L_i\cdot(1,b)$ equals $-1$ for $i\ne b$ and zero otherwise.
This proves the rule. There are three allowed unordered pairs at
each position and, for each such list and each $a\in\{0,1\}$,
exactly one outer digit $b$ works.
\end{proof}

\section{The exact lattice of weighted digit sums}\label{vten:section}

The full symmetrisation in \eqref{eq:VZ8} raises the valuation at every
cut. We ask how much of this gain survives if the choices have arbitrary
weights. There is a converse as well. In the original binomial square,
any rule guaranteeing the full exponent for \emph{every} input and
having at least one unit weight must use every one of the $2^s$ choices.
We prove this by determining an integral lattice of arrays before taking
their sums.

\subsection{A valuation for each character}
Use the repeated upper digit $0\le c<p$ and power $e\ge1$ in
\eqref{eq:VZ8}, with $p$ odd. Thus for a word $w$ of length $n$,
\[
 B(w)=\binom{c(p^n-1)/(p-1)}{[w]_p}^{\!e}.
\]
Put $E=\{0,1\}^s$ with addition modulo two. For $x\in E$, the two
words $k,k'$ take the ordered pair $(d_i,f_i)$ at position $i$ when
$x_i=0$ and its reverse when $x_i=1$. Define the array
\[
 A(x)=B(a,k,b)B(k')-B(a,k)B(k',b).
\]
We allow all ordered input pairs, including equal digits. For
$\lambda\in E$ put $\chi_\lambda(x)=(-1)^{\sum_i\lambda_i x_i}$ and
$S_\lambda=\sum_{x\in E}\chi_\lambda(x)A(x)$. Define signs indexed
by the $s+1$ cuts
\[
 \epsilon_i=(-1)^{\lambda_i}\quad(1\le i\le s),\qquad
 q_i=-\prod_{j=i+1}^s\epsilon_j\quad(0\le i\le s).
\]
Thus $q_s=-1$ and $q_i=q_{i-1}\epsilon_i$. Write $r_\lambda$ for
the number of minus signs in $q_0,\ldots,q_s$, and $u_\lambda$
for the number of maximal consecutive runs of minus signs. Both
are positive. Set $\nu=v_p(e)$ and
\[
 D_\lambda=r_\lambda+\nu+(\min\{\nu,1\})(u_\lambda-1).
\]

\begin{theorem}[Character valuations and the integral lattice]\label{vten:char}
For every input, $v_p(S_\lambda)\ge D_\lambda$. If $1\le c\le p-2$,
the uniform bound is exact whenever $\nu\le1$ or $u_\lambda=1$.
In these cases equality can be attained with only zero and one as
lower digits.

Assume $1\le c\le p-2$ and $\nu\le1$. The $\ZZ_p$-span of all
arrays $A$ is exactly
\begin{equation}\label{vten:lattice}
             \bigoplus_{\lambda\in E}p^{D_\lambda}\ZZ_p\,\chi_\lambda .
\end{equation}
For arbitrary fixed weights $w:E\to\ZZ_p$, with
$\widehat w(\lambda)=\sum_xw(x)\chi_\lambda(x)$, this gives
\begin{equation}\label{vten:formula}
 \min_{\rm inputs} v_p\!\left(\sum_x w(x)A(x)\right)=
 \min_{\lambda\in E}\bigl(D_\lambda+v_p(\widehat w(\lambda))\bigr),
 \qquad v_p(0)=+\infty .
\end{equation}
In particular when $p\nmid e$ the elementary divisors relative to the
full array lattice are $p^j$ with multiplicities $\binom{s}{j-1}$ for
$1\le j\le s+1$.
\end{theorem}

For the trivial character, even if $\nu>1$, this proves the sharp
uniform exponent $s+1+\nu$ in the stated interior range of $c$.
For the square in \cite[Conjecture~7.1]{R7VZ}, $c=(p-1)/2$ belongs to
that range and $\nu=0$. For instance with $s=2$ the four characters
$00,10,01,11$ have respective exponents $3,2,1,2$. The location
of a marked digit matters.

\subsection{Tracking the change of symmetry}
Use the functions $U_d$, shifts $A_d Z$ and constants $C_d,L_d$
from the proof of \cref{thm:digit8}. The subscript on $A_d$ distinguishes
the affine shift from the array $A(x)$. All vector and scalar
residues below are in $\FF_p$. For $0\le m\le\nu$ put
\[
 M_d^{(m)}=
 \begin{cases}
 (e/p^m)C_d(H_c-H_{c-d},H_{c-d}-H_d), & d\le c,\\
 L_d,& d>c .
 \end{cases}
\]
Here $M_d^{(0)}=L_d$. For all integral pairs $Z,W$ and $h\ge0$,
\begin{equation}\label{vten:increments}
 U_d(Z+p^hW)-U_d(Z)
  \equiv p^{h+1+m} M_d^{(m)}\cdot W\pmod {p^{h+2+m}}.
\end{equation}
Indeed, for $d\le c$ start with \eqref{eq:local8} for power one.
Dividing by its unit constant at $Z$ gives a relative change
$1+p^{h+1}z$. Raising to the power $p$ increases the precision
exponent by one and preserves the leading digit, by the binomial
expansion at odd $p$. Iterating and raising to the remaining unit
part of $e$ proves the formula for $m=\nu$, hence for smaller $m$.
For $d>c$ the power-one function is divisible by $p$ and its
increment by $p^{h+1}$. Factoring a difference of $e$-th powers
gives valuation at least $h+e$. For $e\ge2$ one has $e\ge\nu+2$,
and for $e=1$ the assertion is \eqref{eq:local8}.

\begin{proof}[Proof of \cref{vten:char}]
\emph{Step 1. The unnormalised functions.}
Take two arguments $Z,Z'$ and start with
$U_a(Z)+q_0U_a(Z')$. At position $i$ with $(d,f)=(d_i,f_i)$
replace a function $G$ by
\begin{align*}
 &U_d(Z)U_f(Z')G(A_dZ,A_fZ')\\
 &\hspace{12mm}+\epsilon_i U_f(Z)U_d(Z')G(A_fZ,A_dZ').
\end{align*}
These functions have exchange sign $q_0$ initially and $q_i$ after
step $i$. The final evaluation at $(Z,Z')=((c,b),(0,0))$ times
$\binom cb^e$ equals $S_\lambda$. To verify this, interchange the
two complete words in the negative half. The weight changes by
$\prod_i\epsilon_i$, accounting for $q_0$. Removing each successive
digit by the factorial identity in the proof of \cref{thm:digit8}
then gives precisely the two terms above, with multiplicity also
when $d=f$.

\emph{Step 2. Normalisations and induction.}
A plus state is symmetric, has constant residue $K$, and has
increments divisible by $p^{h+1+m}$ when both arguments change by
$(p^h W,p^h W')$. Here $m=\nu$ before the first minus state and
$m=\min\{\nu,1\}$ thereafter. A minus state is alternating, with
residue $L\cdot(Z-Z')$ for $L=(X,Y)$, and satisfies
\[
 G(Z+p^hW,Z'+p^hW')-G(Z,Z')
       \equiv p^h L\cdot(W-W')\pmod{p^{h+1}}.
\]
All states take integral values. Initially for $q_0=+1$ take the
given function with $K=2C_a$. For $q_0=-1$ divide by $p^{1+\nu}$
and take $L=M_a^{(\nu)}$. This follows from \eqref{vten:increments}
and vanishing on the diagonal for minus states.

For each transition divide the output of Step 1 by the factor in the
middle column. The right column gives the new residue data, with $m$
taken from the incoming plus state when needed.
\[
\begin{array}{c|c|l}
 q_{i-1}\to q_i&\text{factor}&\text{new data}\\ \hline
 +\to +&1&2C_d C_f K\\
 +\to -&p^{1+m}&K(C_fM_d^{(m)}-C_dM_f^{(m)})\\
 -\to +&1&2C_d C_f(d-f)Y\\
 -\to -&p&2C_d C_f L+(d-f)Y(C_fL_d-C_dL_f).
\end{array}
\]
For the first row the input increments taken at the shifted arguments
have one extra power of $p$, so the plus condition persists.
For the second row the two evaluations of the input have the same
residue $K$ and vary by multiples of $p^{h+2+m}$. The increments
of the exterior factors therefore give the stated vector by
\eqref{vten:increments}. The numerator vanishes on the diagonal,
so the increment from the origin with $h=0$ also proves integrality
after division. In the third row the evaluations of the input
have residues $(d-f)Y$ and $(f-d)Y$. Their first-order changes
are both $p^{h+1}L\cdot(W-W')$ modulo $p^{h+2}$ and occur with
opposite signs and equal exterior residues. They cancel to this
precision. Changes of the exterior factors are divisible by
$p^{h+1+\nu}$, proving the required plus estimate even when
$\nu\ge1$. In the last row the two input increments add and the
exterior increments multiply the opposite input residues, exactly
as in the propagation of \eqref{eq:diff8}. Again vanishing on the
diagonal proves integrality. This proves all four transitions.

There is one factor $p$ per minus sign, an additional $p^\nu$
at the first minus, and $p^{\min\{\nu,1\}}$ at the start of each
subsequent minus run. This gives $p^{D_\lambda}$. The last state
is minus, so the remaining residue is $C_b L\cdot(c,b)$.

\emph{Step 3. Nonzero realisations.}
Under either sharpness hypothesis every plus-to-minus transition
has $m=\nu$. Since $C_0=1$, $C_1=c^e$ and $1\le c\le p-2$, the
second component of
\[
       C_1M_0^{(\nu)}-C_0M_1^{(\nu)}
       = (e/p^\nu)c^e\bigl(-1/c,1+1/c\bigr)
\]
is nonzero. For an initial minus choose $a=0$ or $1$ so that the
second component of $M_a^{(\nu)}$ is nonzero. For an initial plus
take $a=0$. At each unchanged sign use $(d,f)=(0,0)$, multiplying
the residue data by two. At each sign change use $(0,1)$.
The table shows that each plus scalar and each minus second component
then stays nonzero. The final values with $b=0,1$ cannot both vanish,
since $C_0,C_1$ are units and the linear evaluations differ by $Y$.
This realises the asserted valuations.

\emph{Step 4. The lattice.}
Let $\mathcal L$ be the span of the arrays. Exchanging the input
pairs at a fixed set of positions translates the array by an element
of $E$, so $\mathcal L$ is translation invariant. The operators
\[
      2^{-s}\sum_{y\in E}\chi_\lambda(y)\,A(x+y)
              = 2^{-s} S_\lambda\,\chi_\lambda(x)
\]
project integrally onto the individual characters. They sum to the
identity since $p$ is odd. The lower bounds and the realisations
give \eqref{vten:lattice}. The ideal of values of the linear form
defined by $w$ is unchanged by taking the span. Evaluating on these
character generators proves \eqref{vten:formula}. Finally the
$s$ signs $q_0,\ldots,q_{s-1}$ vary freely while $q_s=-1$, proving
the multiplicity assertion.
\end{proof}

\subsection{The least number of required choices}
The lattice formula gives a sharp lower bound for the support of a uniform averaging rule.
\begin{corollary}[Optimal partial symmetrisation]\label{vten:minimum}
Assume $1\le c\le p-2$, $p\nmid e$, and $1\le j\le s+1$.
If a fixed weight function with at least one unit value guarantees
divisibility by $p^j$ for every input, it has at least $2^{j-1}$
unit values. This is attained by a sum of $2^{j-1}$ terms with
weights one. For $j=s+1$ all weights must be equal modulo $p$.
In particular a nonempty unweighted subset attaining the full
uniform bound must be the entire set of indexed choices.
\end{corollary}
\begin{proof}
Use the basis $v_i$ of $E$ consisting of the suffixes with ones
at $i,\ldots,s$, for $1\le i\le s$. In coordinates $x=\sum y_i v_i$,
a character has degree $\#\{i:q_{i-1}=+1\}=s+1-r_\lambda$ as a
multilinear monomial in $(-1)^{y_i}$. By \eqref{vten:formula},
all degrees above $s+1-j$ have coefficients zero modulo $p$ in
the expansion of $w$. A nonzero multilinear polynomial of degree
at most $D$ on the sign cube of dimension $s$ is nonzero at
least $2^{s-D}$ times. For a nonconstant polynomial take a variable
on which it depends. Its coefficient is nonzero at least
$2^{(s-1)-(D-1)}$ times by induction, and at each such point
at least one choice of the variable gives a nonzero value because
$2$ is invertible. Constants give the base case. Apply this
to $D=s+1-j$.

For equality sum over the subgroup spanned by any $j-1$ of the
suffixes. The only characters with nonzero weight transform are
trivial on those suffixes. They have $r_\lambda\ge j$, and one
has $r_\lambda=j$ by taking all other suffix signs positive.
The transform on that character equals $2^{j-1}$, a unit.
When $j=s+1$ the degree bound is zero.
\end{proof}

For example with three pairs one can obtain a uniform factor $p^3$
by summing only over $000,111,011,100$ (the span of the first
two suffixes), whereas the factor $p^4$ requires all eight terms
for weights in $\{0,1\}$. The qualification on fixed weights
matters. Repeated digit values can identify individual summands
on particular inputs.

\begin{proof}[Proof of \cref{dig:A}]
For $\lambda=0$ every sign is negative. Thus $r_\lambda=s+1$
and $u_\lambda=1$. The bound of \cref{vten:char} gives the uniform
valuation. The binary input in \cref{dig:witness} proves sharpness
for every nonzero $c$, including $p-1$. The
support assertion follows from \cref{vten:minimum} for indicator
functions. The direct proof in \cref{thm:VZ8} already gives the
original conjecture with the full exponent.
\end{proof}

\section{Higher digits by a finite linear representation}\label{digits9}
The character estimates determine the smallest possible valuation. To follow subsequent digits for a particular input we keep the entire alternating function at fixed precision.

A finite linear representation here consists of an initial vector
depending on $a$, a matrix for each inner pair and a terminal
linear functional depending on $b$, all over $\ZZ/p^k\ZZ$.
The matrices act in increasing order of digit significance.
The variable $u$ below is an indeterminate.
\begin{theorem}[Normalised digits]\label{C9}
For odd $p$, the sum $\Ssum$ of \cref{dig:opening}, written out again in \eqref{sum9}, with any fixed exponent $e\ge1$ and upper digit $0\le c<p$ admits a finite linear representation modulo $p^k$ after division by $p^{s+1}$, for each fixed $k\ge1$. The state dimension is independent of the word length $s$. For $p=3,c=1,e=2$ let $B$ count all occurrences of the digit two, including the ends. Then
\[
 v_3(\Ssum)\ge s+1+B,\qquad
 \sum_{\text{equality}}u^B=(2,u)
       \begin{pmatrix}3&2u\\2&u\end{pmatrix}^{\!s}
       \binom{1}{1}.
\]
Only when counting input configurations are the inner pairs
unordered. Each evaluation of $\Ssum$ still uses all $2^s$ choices. For any fixed $j\ge1$ the number $N_j(s)$ with $v_3(\Ssum)=s+1+j$ satisfies
\[
 N_j(s)=\frac{2}{j!}\left(\frac49\right)^j s^j3^s
                      + O_j\big((s+1)^{j-1}3^s\big).
\]
Also $N_0(s)=2\cdot3^s$.
\end{theorem}

\subsection{The sum and the local factor}
Write a word in order of increasing significance, $[w]_p=\sum_{i=0}^{r-1}w_i p^i$ for length $r$. Let
\[
 D(w)=\binom{c(1+p+\cdots+p^{r-1})}{[w]_p}^{\!e},\quad
 D(\varnothing)=1 .
\]
Thus $D(w)$ is the earlier $B(w)$. The letter $B$ without
an argument now counts ternary digits equal to two.
Take digits $a,b$ and $s$ inner pairs $(d_i,f_i)$. Make words $v,w$ by swapping the two members independently at each position. Count both choices even if the entries coincide, and put
\begin{equation}\label{sum9}
 \Ssum=\sum_{\rm choices}
 \big(D(a,v,b)D(w)-D(a,v)D(w,b)\big).
\end{equation}
The special case $c=(p-1)/2$, $e=2$ is the congruence in \cite[Conjecture 7.1]{R7VZ}. The base divisibility and the first digit occur in \cref{thm:VZ8,thm:digit8}. We give an independent derivation controlling arbitrarily many digits. Lower entries exceeding the upper entry give zero.

For integer $z$ define the unit $P(0)=1$ by $P(z)/P(z-1)=z$ if $p\nmid z$ and $1$ otherwise. For $Z=(x,y)$ put
\[
 A_d Z=(c,d)+pZ,\qquad
 U_d(Z)=\left(\frac{P(px+c)}{P(py+d)P(p(x-y)+c-d)}
              \big(p(x-y)\big)^{\mathbf1_{d>c}}\right)^{\!e}.
\]
The power with exponent zero means $1$. For $x,y\ge0$ the decomposition of factorials into units and multiples of $p$ gives
\begin{equation}\label{strip9}
                 \binom{px+c}{py+d}^{\!e}=U_d(Z)\binom xy^{\!e}.
\end{equation}
In a borrow the factorial of $x-y-1$ occurs in place of that of $x-y$, giving precisely $p(x-y)$. For $x=y$ and $d>c$ the extra factor vanishes, and for $y>x$ both sides vanish.

\begin{lemma}[Coefficientwise approximation]\label{restricted9}
For odd $p$, $U_d$ extends to $\ZZ_p\langle x,y\rangle$, the power series with integral coefficients tending to zero in the $p$-adic norm. It is constant modulo $p$ in this ring, equal to $\binom cd^e$. If $d>c$ it lies in $p^e\ZZ_p\langle x,y\rangle$. Polynomial approximations to every coefficient precision are effective.
\end{lemma}
\begin{proof}
Set $Q(j)=\prod_{i=1}^{p-1}(pj+i)$. Then $Q(j)/Q(0)=1+p^2 R(j)$ for a polynomial $R\in\ZZ_p[j]$ of degree at most $p-1$. For the linear coefficient use $\sum_{i=1}^{p-1}1/i\equiv0\bmod p$, by pairing $i$ with $p-i$. For nonnegative integers $x$ expand
\[
 B_0(x)=\prod_{j=0}^{x-1}(1+p^2R(j))=\sum_{r\ge0}p^{2r}E_r(x),
 \qquad E_r(x)=\sum_{0\le j_1<\cdots<j_r<x}\prod_{\nu=1}^r R(j_\nu).
\]
The term $E_0$ is $1$. The forward difference of $E_r$ is $R(x)E_{r-1}(x)$, and $E_r(0)=0$ for positive $r$. Summation in the binomial basis gives a polynomial of degree at most $rp$ whose binomial coefficients belong to $\ZZ_p$, since the forward differences at zero are integral. In ordinary coefficients each term has valuation at least
\[
             2r-v_p((rp)!)\ \ge\ 2r-\frac{rp}{p-1}\ \ge\ r/2 .
\]
Thus the series converges coefficientwise in the restricted ring and $B_0\equiv1\bmod p$. Its defining product recurrence holds by continuity on $\ZZ_p$, giving the same signed products on negative integers. In $P(px)=Q(0)^x B_0(x)$ the powers of $Q(0)$ cancel in the three-term ratio. Only $B_0(x)/(B_0(y)B_0(x-y))$ remains. The short products involve units $i+pz$ for $0<|i|<p$ and, in a borrow, the stated extra factor. Inverting a series with invertible constant term and other coefficients divisible by $p$ uses a convergent geometric series. This proves all assertions.

Concretely, modulo $p^h$ discard $r\ge2h$, retaining degree at most $n=p(2h-1)$ for $B_0$. To use full product samples instead, take ordinary forward differences up to order $n$ with $h+v_p(n!)$ digits. Conversion to ordinary coefficients divides by at most $n!$ in valuation. Interpolation of any integral monomial of higher degree at $0,\ldots,n$ still has integral coefficients, by remainder modulo $\prod_{i=0}^n(X-i)$. Hence the discarded series, coefficientwise zero modulo $p^h$, does not reappear through interpolation. This detail permits the implementation in \file{digits.py}.
\end{proof}

\subsection{An alternating operator}
Use $Z'=(x',y')$. For a series $H$ with $H(Z',Z)=-H(Z,Z')$ define
\begin{align}
 G_a(Z,Z')&=(U_a(Z)-U_a(Z'))/p, \label{start9}\\
 T_{df}H&=\frac{U_d(Z)U_f(Z')H(A_dZ,A_fZ')
                   +U_f(Z)U_d(Z')H(A_fZ,A_dZ')}{p}.\label{transfer9}
\end{align}

\begin{proposition}\label{finite9}
These operations are integral in ordinary coefficients. Each $T_{df}$ is a $\ZZ_p$-linear endomorphism of the alternating restricted series, preserving congruences modulo $p^k$. For $H_s=T_{d_sf_s}\cdots T_{d_1 f_1}G_a$,
\begin{equation}\label{end9}
             p^{-s-1}\Ssum=\binom cb^{\!e}H_s((c,b),(0,0)).
\end{equation}
\end{proposition}
\begin{proof}
Modulo $p$ the two unit factors are constants and $A_d Z$ is the constant $(c,d)$. Thus the numerator in \eqref{transfer9} vanishes coefficientwise by exchange of the arguments. It remains alternating after division, and the initial assertion follows from \cref{restricted9}. For a difference $p^kH$ with $H$ alternating, linearity gives $p^kT_{df}H$. This is why the denominator at each step costs no accumulating precision.

In the negative part of \eqref{sum9} interchange the two entire words. Both parts now have $b$ attached to the first word. Strip $a$ in the two parts by \eqref{strip9}. Their difference is $pG_a$ evaluated at the two shorter upper and lower pairs, times the remaining binomial powers. Removing the next inner digits in both orders replaces $H$ by $pT_{df}H$. After all $s$ removals the remaining pairs are $(c,b)$ and $(0,0)$, giving \eqref{end9}.
\end{proof}

\begin{proof}[Proof of the finite representation in \cref{C9}]
Take polynomial representatives of all $U_d$ modulo $p^{k+1}$ of degree at most $D$. In $H(A_dZ,A_fZ')$ every term of total output degree $j$ is divisible by $p^j$. Thus terms of degree above $k$ vanish modulo $p^{k+1}$ before multiplication. After multiplication and division the result modulo $p^k$ has degree at most $k+2D$, independent of the input degree. The initial state also satisfies this bound. Choose alternating lifts by taking opposite coefficients for exchanged monomials and zero on fixed monomials. By \cref{finite9} the action is independent of the lifts. The finite free module of alternating polynomials of this bounded degree over $\ZZ/p^k$ therefore suffices. In particular, each $N_j(s)$ has a rational generating function in $s$, using $k=j+1$ and counting walks in the finite state set.
\end{proof}

\begin{corollary}[Counting borrow digits]\label{borrow9}
Let $b_c$ count all displayed digits exceeding $c$. Then
\[
           v_p(\Ssum)\ \ge\ s+1+(e-1)b_c,
\]
where $v_p(0)=+\infty$.
\end{corollary}
\begin{proof}
Each excessive initial digit contributes $e-1$ to the valuation of $G_a$. A pair with $m=1,2$ excessive digits contributes at least $em-1\ge(e-1)m$ in the normalised operator, by \cref{restricted9}. For $m=0$ use \cref{finite9}. An excessive terminal digit gives zero.
\end{proof}

\subsection{More than two words}
For $m\ge2$ let $Z_1,\ldots,Z_m$ be independent pairs of variables. Given digits $i_1,\dots,i_m$, form
\[
 \sum_{\pi\in S_m}\prod_{\nu=1}^m U_{i_{\pi(\nu)}}(Z_\nu)
 H\big(A_{i_{\pi(1)}} Z_1,\ldots,A_{i_{\pi(m)}} Z_m\big).
\]
For alternating $H$ this expression is alternating by reindexing, with repeated digits counted with multiplicity. Each monomial involving a positive degree in $r$ distinct variable pairs has coefficient divisible by $p^r$: each active pair contributes a nonconstant part of a unit factor or a positive-degree term from a shift. In an alternating output a monomial with two absent pairs has zero coefficient, since it is fixed by a transposition. Thus the whole sum is divisible by $p^{m-1}$ in the restricted ring. After division the same finite-state argument works at precision $k$ with $U_d$ computed to $k+m-1$ digits and output degree bounded by $k+m-2+mD$. This assertion concerns the operator and alternating initial data. Individual unsymmetrised summands need not have this divisibility.

\subsection{The first digit after the borrow correction for all odd primes}
There is a small state space even when the number of borrow digits grows. Write $\dif h=h(Z)-h(Z')$, $z_i=(c,i)$ and $H_j=\sum_{r=1}^j1/r\in\FF_p$. Set $H_0=0$. For $i\le c$ put
\[
 C_i=\binom ci^e,\qquad
 l_i=e C_i\big((H_c-H_{c-i})x+(H_{c-i}-H_i)y\big).
\]
For $f>c$ put $\beta_f=((-1)^{f-c-1}c!(f-c-1)!/f!)^e$ and write $h_*=(x-y)^e$.

\begin{proposition}\label{sharpall9}
Divide the sum by $p^{s+1+(e-1)b_c}$. Its residue is computed with states $\dif h$ where $h$ lies in the span of $x,y,h_*$ over $\FF_p$. Start with $h=l_a$ for $a\le c$ and $h=\beta_a h_*$ otherwise. At an inner pair replace $h$ by the following polynomial, exchanging the entries to put a single excessive digit last.
\begin{align*}
 d,f\le c:\quad &C_dC_f(\nabla h(z_d)+\nabla h(z_f))\cdot Z
       +(h(z_d)-h(z_f))(C_f l_d-C_d l_f),\\
 d\le c<f:\quad & C_d \beta_f(h(z_f)-h(z_d))h_*,\\
 d,f>c:\quad &0.
\end{align*}
The output is $C_b(h(z_b)-h(0,0))$ for $b\le c$ and zero otherwise.
\end{proposition}
\begin{proof}
The complete-block quotient in the proof of \cref{restricted9} is $1$ modulo $p^2$ in ordinary coefficients. For $r\ge2$ this follows from the factorial estimate, using $v_3(6!)=2$ when $(p,r)=(3,2)$. For $r=1$ all terms in $Q(j)/Q(0)-1$ of degree below $p-1$ have a factor $p^2$ retained in summation since the factorials up to $(p-1)!$ are units. The leading term has a factor $p^{p-1}$, losing at most one power in summation. For $p=3$ the only possible loss cancels in the quotient as verified explicitly below. The short products then give $U_i=C_i+p l_i\bmod p^2$ and $U_f/p^e=\beta_f h_*\bmod p$ for excessive $f$. After extracting the corrections of \cref{borrow9}, first-order expansion at the two shifts gives the first formula. With one excessive digit the full denominator is $p^e$, so the two constant evaluations of the input suffice. With two excessive digits $2e>1+2(e-1)$. The endpoint follows from \eqref{end9}.
\end{proof}

\begin{corollary}[A collapse for $p\mid e$]\label{extra:aux2}
Counting inner pairs as unordered, if $p\mid e$ let $M$ count the pairs $0\le d\le c<f<p$ with $(c-f)^e\ne(c-d)^e$ in $\FF_p$. Exactly
\[
                  c(p-1-c) M^s
\]
configurations attain the bound of \cref{borrow9}, with $M^0=1$.
\end{corollary}
\begin{proof}
All $l_i$ vanish and $\nabla h_*=0$ in characteristic $p$. The initial digit must exceed $c$, each pair must have exactly one excessive digit and pass the displayed test, and the last digit must be strictly below $c$. There are $p-1-c$ possible initial digits, $M$ admissible
pairs at every step and $c$ choices for the last digit. The
product of the remaining nonzero scalars is nonzero. With ordered
input pairs the count would be multiplied by $2^s$, since each
admissible pair has two distinct digits.
\end{proof}

\subsection{Gaps between runs and the power of the binomial}\label{vten:gaps}
The coefficientwise control of the stripped factorials yields a
stronger version of \cref{vten:char} for high powers. Keep its signs,
and let $g_1,\ldots,g_{u_\lambda-1}$ count the consecutive plus
signs strictly between successive minus runs. Leading plus signs
are excluded.
\begin{proposition}\label{vten:gapbound}
For every choice of digits one has
\[
 v_p(S_\lambda)\ \ge\
 r_\lambda+\nu+\sum_{j=1}^{u_\lambda-1}\min\{\nu,2g_j+1\}.
\]
If $1\le c\le p-2$ and $2g_j+1\ge\nu$ for every gap, the bound is
sharp with binary lower digits. For the same interior range of $c$, \eqref{vten:lattice}
and \eqref{vten:formula} hold for $v_p(e)\le3$, with
$D_\lambda$ replaced by $r_\lambda+\nu u_\lambda$.
\end{proposition}
\begin{proof}
It suffices to consider $\nu\ge2$. Work in the restricted series
ring on $Z,Z'$ and use ordinary coefficient valuations. For each
$U_d$ in \cref{vten:char} its nonconstant part is divisible by
$p^{\nu+1}$, its degree at least two part by $p^{\nu+2}$ and the
linear coefficient after division by $p^{\nu+1}$ reduces to
$M_d^{(\nu)}$. Indeed the power-one expansion follows from the
proof of \cref{sharpall9}. Raising a unit series of this form to the
$p$-th power increases both bounds by one, by the binomial expansion
for odd $p$. An excessive digit gives a factor $p^e$, where
$e\ge\nu+2$.

We perform the signed operations of \cref{vten:char}, keeping the
following stronger conditions. A normalised minus state is alternating
and linear modulo $p$ in ordinary coefficients. A plus state is
symmetric, constant modulo $p$ and its part of total degree at
least two has valuation at least $\gamma$. For the initial plus
signs take $\gamma=\nu+2$. For the $g$-th consecutive plus sign
following a minus sign take $\gamma=\min(\nu+2,2g+1)$.

The initial states satisfy these conditions. For a minus-to-minus
transition, terms of degree $j$ after the shifts acquire a factor
$p^j$. The constant vanishes by alternation and division by $p$
leaves the required shape. For minus-to-plus, the shifted linear
part has no terms of degree at least two, and the remaining input
has valuation at least one. Thus its degree at least two terms
after the shifts have valuation at least three. Multiplication
by the outside factors respects this bound. Each plus-to-plus
transition enhances $\gamma$ to $\min(\nu+2,\gamma+2)$ since
linear input produces no quadratic terms under the shifts, and
an outside linear term multiplying a shifted linear term has
valuation at least $\nu+2$.

For plus-to-minus write the incoming state as
$K+R\cdot(Z+Z')+p^\gamma Q(Z,Z')$, where $Q$ is symmetric and
contains only terms of degree at least two. The shifted constant
and linear parts are identical in the two orders. In the difference
of the evaluations of $Q$ the constant term cancels, and each
positive degree $j$ gains $p^j$. The difference of the outside
products has zero constant term and linear and higher parts
divisible by $p^{\nu+1}$ and $p^{\nu+2}$ respectively.
Consequently division by $p^{1+\min(\nu,\gamma)}$ gives an
integral minus state, linear modulo $p$. If $\gamma>\nu$, the
part involving the difference of evaluations of $Q$ disappears
modulo $p$ after division, leaving exactly the plus-to-minus
residue rule of \cref{vten:char} with $m=\nu$. This proves the bound. For sharpness the only remaining issue
is a tie $\gamma=\nu$.

Suppose $2g_j+1\ge\nu$ throughout. We show that in a tie the
second component $Y$ still follows the same rule. Fix integers
$x,x'$ and use degree only in $y,y'$ for $Z=(x,y),Z'=(x',y')$.
For $U_d$ of power one, the coefficient of $y^k$ is divisible by
$p^k$. Indeed $Q(-1-j)=Q(j)$ for the block polynomial
$Q(j)=\prod_{i=1}^{p-1}(pj+i)$, so $P(-py)P(py)=1$ for integral
$y$. The complete-block ratio at fixed $x$ is therefore
\[
       P(px)\left(\prod_{j=0}^{x-1}Q(j-y)\right)^{-1}
\]
with signed products for $x<0$. This and the short factors are
products of integral series in $py$ because all denominators have
unit constant term. The identity extends to restricted series by
uniqueness on the integers. Consequently the coefficients of $U_d$
of degrees at least three have valuation at least $\nu+3$, except
possibly the cubic for $p=3$, of valuation at least $\nu+2$.
For $d\le c$ expand about the constant term. A product of $j$
nonconstant terms contributing to degree $k$ has valuation at least
$k$, and $\binom ej$ has valuation at least $\nu-v_p(j)$. For
$k\ge4$, $k-\lfloor\log_p k\rfloor\ge3$. For $d>c$ use
$e\ge p^\nu\ge\nu+3$ here.

Maintain two refinements at fixed $x,x'$. In minus states the part
of degree at least three is divisible by $p^2$, except for pure
cubes at $p=3$, which are divisible by $p$. In plus states the
part of degree at least two has valuation at least
$\min(\nu+2,2g+2)$, using $\nu+2$ for initial plus signs.
The initial assertions follow from the preceding estimates.
In a minus-to-plus step the incoming quadratic terms give identical
quadratic coefficients in both orders, since the shifted first
coordinates are independent of $d,f$. The exterior products agree
modulo $p^{\nu+1}$. Higher terms gain at least $p^2$ in degrees
at least two, and a pure cube at $p=3$ gains $p^3$ there since
$\binom32=3$. This gives valuation at least four when $\nu\ge3$.
A plus-to-plus step gains two up to the stated cap as before.
A minus-to-minus step gains three on degrees at least three before
division by $p$, with all nonconstant exterior coefficients
divisible by $p^{\nu+1}$.

In a plus-to-minus step the incoming terms of degree at least two
now have valuation at least $\nu+1$. Their shifted coefficients of
degree $k\ge1$ gain $p^k$. In particular they contribute nothing
to $Y$ after division by $p^{\nu+1}$ and reduction modulo $p$.
The shifted linear parts have identical linear coefficients in
both orders. Only the exterior factors contribute to $Y$ and give
the stated rule, since the shifted inputs both reduce to $K$.
For degree at least three in this same step the exterior products
satisfy the bounds just proved for $U_d$, with the same possible
pure cubes. An exterior quadratic times a shifted linear term has
valuation at least $\nu+3$. Thus the minus refinement persists.
This verifies the induction for $\nu\ge3$, the only range with
possible ties. The binary realisations in \cref{vten:char} use
only $K$ and $Y$, so they still work. Every gap is nonempty, and
hence the lattice argument applies to all characters for $\nu\le3$.
\end{proof}

\section{An exact formula for large powers and a finite rule for all powers}\label{wel:sec}
The contribution of a long interaction can be smaller than the sum
of the contributions from separate runs. We compute this interaction
by taking logarithms \emph{before} the Walsh transform. In particular,
fixing the character and increasing the divisibility of the exponent
eventually costs only one extra digit per additional power of $p$,
irrespective of the number of runs. At intermediate powers the unit
part of the exponent can affect the answer.

\subsection{The intercept and the threshold}
Throughout this section $p$ is odd. Keep the notation of
\cref{vten:char}. Set $T=s+1$ and form the even set
\[
 M=\{j:1\le j\le s,\ \lambda_j=1\},\qquad
 \mathcal B=M\cup\{T\}\cup
 \begin{cases}\{0\},& |M|\ \text{even},\\
 \varnothing,& |M|\ \text{odd}.
 \end{cases}
\]
Write $i=\min \mathcal B$, $R=\mathcal B\setminus\{i,T\}$, $n=|R|$, and put
\begin{align}
 \eta &=
 \begin{cases}
  1+v_p(n),& i=0,\ n>0,\ p-1\mid n,\\
  0,&\text{otherwise},
 \end{cases}\notag\\
 d&=T-i+\sum_{j\in R}(j-i)+v_p(n!)-\eta .
 \label{wel:cost}
\end{align}
The number $n$ is even. For the trivial character $d=T$. If
$b_1<\cdots<b_{2u}$ list $\mathcal B$, the minus cuts are the integers in
$[b_1,b_2),[b_3,b_4),\ldots,[b_{2u-1},b_{2u})$, whence
$u=u_\lambda$. Denote the minimum of $v_p(S_\lambda)$ over all
digits by $m_\lambda(e,c)$.

\begin{theorem}[Single interaction]\label{wel:main}
Suppose $1\le c\le p-2$. For $\nu=v_p(e)\ge1$ one has
\[
 m_\lambda(e,c)\ \ge\ \min\{\nu+d,\,2\nu+r_\lambda\}.
\]
If $\nu>d-r_\lambda$, then
\[
 \boxed{m_\lambda(e,c)=\nu+d.}
\]
If $u_\lambda=2$ and $1\le\nu<d-r_\lambda$, then
$m_\lambda(e,c)=2\nu+r_\lambda$. Both equalities are attained
with binary lower digits. In particular, for any fixed length
the character lattice is explicitly diagonal for all sufficiently
large $\nu$, with exponents $\nu+d$ calculated separately for each
character by \eqref{wel:cost}.
\end{theorem}

We prove the theorem in three steps. First we show that all
interactions of order at least two have the second valuation bound.
Next we estimate mixed differences of a unit factorial. Finally we
calculate the first interaction and prove the two sharpness claims.

\subsection{Separating interactions by their support}
Use signs $z_j=\pm1$ at \emph{all} positions $0,\ldots,T$.
There are two rows. At an inner position $j$ put $d_j$ in the
first row and $f_j$ in the second when $z_j=1$, interchanging
them otherwise. At the left endpoint insert $a$ in just one row,
the first if $z_0=1$ and the second otherwise. Similarly insert $b$
at the right endpoint according to $z_T$. An omitted endpoint is
deleted from its row. Let $F$ be the product of the two resulting
binomials to the power $e$ with upper digit $c$ repeated to the
respective lengths. This convention is also used for an empty row,
whose value is one. For functions on these signs use the normalised
coefficient
\[
 [J]F=2^{-(T+1)}\sum_z F(z)\prod_{j\in J}z_j .
\]
Fixing $z_0=1$ and subtracting the two terminal choices gives the
array difference of \cref{vten:char}. Exchanging both entire rows
negates all signs and preserves the even character $\mathcal B$. Thus
$S_\lambda=2^{s+1}[\mathcal B]F$.

For a nonempty even set $J$ let $w(J)=\max J-\min J$. A set $J$
crosses a cut $k$ when both $J\cap[0,k]$ and $J\cap[k+1,T]$
are nonempty. If a list of even sets has symmetric difference $\mathcal B$,
each minus cut is crossed by at least one member, since an odd
number of elements of $\mathcal B$ lie to its left. Thus the sum of the
widths is at least $r_\lambda$. If there are two minus runs and
two nonempty sets with equality in this bound, their crossed
intervals must be exactly the two runs. Every element of either
set then belongs to $\mathcal B$, so the sets are precisely the two
endpoint pairs.

First assume that every digit is at most $c$. All one-digit
binomials are units. Divide each factor of the stripped product
\eqref{strip9} at power one by its value $\binom cd$ at zero
tail. The product of the removed constants is independent of
$z$ and is a unit. Let $L$ be the sum of the $p$-adic logarithms
of the normalised factors. Each is a principal unit by
\cref{restricted9}. The two rows at any given position are treated
together, so $L$ is even under simultaneous sign reversal.
Each local logarithm at position $k$ depends only on positions
$k,\ldots,T$. Changing the sign at $j>k$ changes its tail
arguments by multiples of $p^{j-k-1}$, including when the length
at the terminal position changes. The corresponding change in
the logarithm has valuation at least $j-k$ by
\eqref{vten:increments} for exponent one and the isometry of
the logarithm on principal units. Taking the difference at
$j=\max J$ shows
\[
                         v_p([J]L)\ge w(J).
\]
Up to the removed scalar, $F=\exp(eL)$. For a character
$\chi_J=\prod_{j\in J} z_j$,
\[
 \exp(e[J]L\,\chi_J)
  =\cosh(e[J]L)\big(1+\chi_J\tanh(e[J]L)\big).
\]
The even factor is a unit. For $v_p(t)\ge1$ the quantity
$\tanh(t)$ has the same valuation as $t$ and is congruent to
$t$ modulo $p^{v_p(t)+1}$ when $t\ne0$. This follows from
$(\exp(2t)-1)/(\exp(2t)+1)$ and the exponential series.
Multiplying the factors, and absorbing the constant term of $L$
and all even factors in a common unit, gives a sum over families
of distinct nonempty even sets with symmetric difference $\mathcal B$.
Every term with $h$ sets has valuation at least
$h\nu+r_\lambda$. The term with one set has valuation
$\nu+v_p([\mathcal B]L)$.

If an excessive digit occurs, keep its full local factor of
power $e$ outside the logarithm. At each position containing
such a digit, group all the factors there together. This function
is even and divisible by $p^e$. After that division it is an
integral restricted series in the two tails for each fixed
assignment at the position, by \cref{restricted9}. Its nonempty
even coefficients before division therefore have valuation
at least $e+w(J)-1$ by the same last-variable difference,
now using ordinary integrality. Its constant coefficient has
valuation at least $e$. At the last position a digit $b>c$
makes $F$ zero. Multiplying the untreated factors by the
ordinary logarithmic expansion at the other positions and using
the cut bound shows that the valuation is at least
$r_\lambda+e-1\ge r_\lambda+2\nu$ for $\nu\ge1$.

\subsection{Mixed differences of unit factorials}
Extend $\log$ to $\ZZ_p^\times$ by making it zero on roots of
unity of order prime to $p$. For an integer $h=b_0 p^m$ with
$0\le b_0<p$, $m\ge1$, set
\[
 G_h(y)=\log\frac{P(y+h)}{P(y)},\qquad
 H_h(y)=\log(1+h/y)\quad (p\nmid y).
\]
Write $\Delta_\delta f(y)=f(y+\delta)-f(y)$. Below $\Delta$
denotes a product of $l$ such differences in steps $\delta_j$
divisible by $p$, and $D=\sum_j v_p(\delta_j)$. We take all steps
nonzero, since a zero step annihilates the product of differences.

\begin{lemma}\label{wel:difference}
For a unit $y$ and $l\ge0$ one has
\[
 \Delta H_h(y)\equiv (-1)^l l!\,h\,y^{-l-1}\prod_j\delta_j
                \pmod{p^{m+D+v_p(l!)+1}} .
\]
For $y\in p\ZZ$ and $l\ge1$,
\[
 v_p(\Delta G_h(y))\ge m-1+D+v_p((l-1)!).
\]
When $p-1\nmid l$ the latter lower bound improves to
$m+D+v_p(l!)$. When $p-1\mid l$ one has
\begin{equation}\label{wel:lead}
 \Delta G_h(y)\equiv
 (-1)^l b_0p^{m-1}(l-1)!\prod_j\delta_j
 \pmod{p^{m+D+v_p((l-1)!)}} .
\end{equation}
\end{lemma}
\begin{proof}
In the logarithm of a unit perturbed by steps divisible by $p$
the mixed difference selects the terms containing every step.
For $N$ steps $\rho_1,\dots,\rho_N$ the coefficient of
$\prod_j\rho_j^{1+a_j}$ in the difference of $\log y$ is
\[
 \frac{(-1)^{N+A-1}(N+A-1)!}
      {y^{N+A}\prod_j(1+a_j)!},\qquad A=\sum_j a_j .
\]
This follows from the convergent expansion of $\log(1+t/y)$ by
inclusion and exclusion. The denominator loses at most
$\lfloor A/(p-1)\rfloor$ powers, since
$v_p((a+1)!)\le a/(p-1)$. For $H_h$ include $h$ as one more
step. All $A\ge1$ gain at least one power over $A=0$, proving
the first formula.

For $G_h$ with $y\in p\ZZ$, apply the same expansion with
$N=l$ to the factors $y+t$ for $1\le t\le h$, $p\nmid t$.
The inverse powers of the units are now summed over $b_0$
complete reduced residue systems modulo $p^m$. For every $k\ge1$
their sum $S_k$ satisfies
\[
 S_k\equiv
 \begin{cases}
 -b_0p^{m-1}\pmod{p^m},&p-1\mid k,\\
 0\pmod{p^{m+v_p(k)}},&p-1\nmid k .
 \end{cases}
\]
For the first line, passing from modulus $p^{j}$ to $p^{j+1}$
multiplies the sum by $p$ modulo $p^{j+1}$, by expanding the
$p$ lifts of each unit to first order and using
$p\mid\sum_{a=0}^{p-1}a$. The starting sum per system is $-1$ modulo $p$.
For the second line, multiply representatives by a unit $u$ with
$u^k\not\equiv1\bmod p$. This permutes the classes and a change
of representative by a multiple of $p^m$ changes the inverse
$k$-th power by a multiple of $p^{m+v_p(k)}$, by the binomial
formula or successive $p$-th powering. Thus the sum vanishes to
that precision.

At $A=0$ these estimates prove the claimed bounds and leading
coefficient. For $A\ge1$, $(l+A-1)!$ contains $l!$, and the
extra powers in the steps more than compensate the factorial
denominators, gaining at least one over $m-1+D+v_p(l!)$.
This proves all the assertions.
\end{proof}

\subsection{The first interaction}
We show that the minimum valuation of $[\mathcal B]L$ over nonexcessive
digits equals \eqref{wel:cost}. We may fix $z_0=1$ by simultaneous
sign reversal. The signed difference at $T$ attaches $b$ first
to one row and then to the other. More explicitly, for a row with
upper and lower entries $X,Y$ before adding the terminal digit,
of length $m$, take the logarithm of
\[
 \frac{\binom{X+c p^m}{Y+b p^m}}{\binom XY}.
\]
Subtract the analogous logarithm for the other row. Averaging this
difference against the signs in $M$ gives $2[\mathcal B]L$.
The removed one-digit constants cancel. At a position $k<T$,
write $X_k,Y_k$ for the upper and lower entries obtained by
retaining the positions $k,\ldots,T-1$ in the row. Stripping
the two factorials down to their units shows that the
contribution there, with $m=T-k$, is
\begin{equation}\label{wel:unitratio}
 G_{cp^m}(X_k)-G_{bp^m}(Y_k)
                  -G_{(c-b)p^m}(X_k-Y_k).
\end{equation}
The last one-digit constants are the same for both rows.
If $Y_k=d+y$ with $y\in p\ZZ$, then
\[
 G_h(d+y)=G_h(y)+\sum_{a'=1}^d H_h(y+a').
\]
The complementary argument $X_k-Y_k$ similarly has low digit
$c-d$. All these digits are nonexcessive. Signed summation in
marked positions is a mixed difference, up to a sign and a
power of two. For fixed unmarked positions the steps in $Y_k$
at marked $j>k$ are $\pm p^{j-k}(d_j-f_j)$ and those in
$X_k-Y_k$ are their negatives.

Suppose $i=0$. Then $|M|=n$ is even. The terms at $k\ge1$
cancel after signed averaging by exchanging all the inner pairs,
since the marked sign product is unchanged. Only $k=0$ in the
first row remains. If $n=0$ the width bound gives $T$. For
$n>0$ apply \cref{wel:difference} to \eqref{wel:unitratio}.
The short terms have valuation at least $T+\sum_{j\in R}j+v_p(n!)$.
The two complete blocks have this bound unless $p-1\mid n$,
when their common lower bound loses $\eta$. In that exceptional
case the leading terms in \eqref{wel:lead} add with multiplier
$b+(c-b)=c$, because $n$ is even. For every marked pair choose
$(0,1)$ and every unmarked pair $(0,0)$. This gives equality
independently of the unmarked assignments. Outside that case,
including $n=0$, take the same pairs and set $b=0$. Changing
$a$ from zero to one removes just the final short term in the
complementary argument. Its mixed difference has exactly the
claimed valuation by the first formula of \cref{wel:difference}.
Thus at least one of these two choices attains the bound.

Suppose $i>0$. Then $|M|=n+1$ is odd. Contributions in positions
$k>i$ are independent of $z_i$ and vanish. At $k<i$ the mixed
difference now uses all $n+1$ marked variables. Even the weaker
complete-block estimate gives valuation at least
\[
 T-k-1+\sum_{j\in M}(j-k)+v_p(n!)
                         =d+(n+2)(i-k)-1>d .
\]
At $k=i$ the two rows give identical contributions after including
the subtraction and interchanging the inner pairs, since the
character is odd in these signs. The difference at $i$ removes
the complete blocks and leaves a sum of short terms. The remaining
$n$ differences give the bound $d$. With the same binary pairs
as above, now including $(0,1)$ at $i$, and $b=0$, exactly one
short term remains in the first row, again of exact valuation
$d$. Its leading residue after division is independent of higher
unmarked digits by \cref{wel:difference}. Thus averaging does not
lose a digit. This finishes the calculation of the first interaction.

\begin{proof}[Completion of the proof of \cref{wel:main}]
The decomposition by supports proves the lower bound. If
$\nu>d-r_\lambda$, the single interaction has strictly lower
valuation on the attaining binary input than every other term.
This proves the first equality.

For two runs and $1\le\nu<d-r_\lambda$, only the product of
the two endpoint pair coefficients can contribute at valuation
$2\nu+r_\lambda$. We verify that these coefficients simultaneously
attain their widths. Use $(0,1)$ at all marked inner positions and
$(0,0)$ elsewhere. For $d'=0,1$ write
\[
 \alpha_{d'}=H_c-H_{c-d'},\qquad
 \beta_{d'}=H_{c-d'}-H_{d'}.
\]
For a pair of endpoints $j<k$ all positions earlier than $j$
give zero after division by $p^{k-j}$ and reduction modulo $p$,
by taking the last-variable difference. Later positions are
independent of $z_j$. At $j$ the leading increment of the local
logarithm is given by $(\alpha_{d'},\beta_{d'})$ by
\eqref{vten:increments} at exponent one, dividing by the constant
unit. In particular with the first sign assigning the zero digit
to the first row, the normalised pair coefficient for $0<j<k<T$
reduces to $-(\beta_0-\beta_1)/2$. Indeed the two lower digits
at $k$ have opposite sign coefficients $-1/2$ and $1/2$ in the
two rows, and interchanging the assignments at $j$ takes the
difference of the two gradients. For $j=0$ and $k<T$ the answer
is $-\beta_a/2$, since only the row starting at $a$ contributes.
For $0<j<k=T$ the terminal signed difference is $(c,b)$ in the
first row and its negative in the second, so the answer is
$\big(c(\alpha_0-\alpha_1)+b(\beta_0-\beta_1)\big)/2$.
Now $\beta_0-\beta_1=1+1/c$ is a unit and
$c(\alpha_0-\alpha_1)=-1$. We may choose $b=0$ and
$a\in\{0,1\}$ with $\beta_a\ne0$. The pair product therefore
attains its bound. The lattice assertion follows by the integral
character projections of \cref{vten:char}.
\end{proof}

\subsection{An exact sharpness criterion at a two-run tie}
For two runs the remaining boundary occurs when a single interaction
and a pair of interactions have the same valuation. We now decide
when cancellation at this first digit is unavoidable.
\begin{proposition}\label{wel:tiecriterion}
Assume $1\le c\le p-2$, $u_\lambda=2$ and write
$\mathcal B=\{i,j,k,T\}$ in increasing order. Suppose
$\nu=d-r_\lambda=2(k-i)-\eta$ and put
$z=e/p^\nu\bmod p$. For $p\ge5$ define
\[
 A_p=\frac{1}{p}\sum_{h=1}^{p-1}h^{-2}\pmod p
\]
by summing in $\ZZ_p$ before dividing. Then
$m_\lambda(e,c)=2\nu+r_\lambda$ unless all three conditions below hold.
\begin{enumerate}
\item $c=1$,
\item $2z=1$ in $\FF_p$,
\item either $i>0$ or $i=0,\ p\ge5,\ A_p=1$.
\end{enumerate}
If all three conditions hold then
$m_\lambda(e,c)\ge2\nu+r_\lambda+1$.
In particular for $2\le c\le p-2$ and two runs one has the closed
formula $m_\lambda(e,c)=\min(\nu+d,2\nu+r_\lambda)$
for every $\nu\ge1$.
\end{proposition}

\begin{proof}
Here $n=2$, so $\nu\ge3$. Excessive digits contribute above the
target valuation since $e-1>2\nu$. On the other inputs write
$\ell_J=p^{-w(J)}[J]L$ for the two endpoint pairs, and
$\ell_{\mathcal B}=p^{-d}[\mathcal B]L$. By the support argument only one single
interaction and one product of two interactions may contribute.
After removing the common unit, the residue at the target is
\[
 z\ell_{\mathcal B}+z^2\ell_{\{i,j\}}\ell_{\{k,T\}}.
\]
This is an identity in $\FF_p$ with the indicated reductions.

First take $c\ge2$, so $p\ge5$. Use $b=0$ and the binary choices
of the two-run proof, except at $k$ where we take $(t,t+1)$
for $t=0,1$. The first pair residue is fixed and nonzero.
The last pair residue is $-c/(2(c-t))$, so it changes.
The single residue stays fixed. Indeed all short-term leading
differences depend only on their low digit and step differences.
For $i=0$ a complete block may also occur. Changing $t$ adds
a third difference with step $\pm p^k$, so the weak estimate
of \cref{wel:difference} gives at least $T-1+j+2k=d+k-1>d$.
One of the two inputs therefore attains the bound.

Suppose $c=1$. Equal marked digits give zero by cancellation.
By exchanging the two entries of individual pairs we may assume
$(0,1)$ at all marked positions. This changes at most the overall
sign. Unmarked digits are arbitrary in $\{0,1\}$. The removed
unit is one modulo $p$. Set $u=(1-2a)(1-2b)$. We claim that
\[
 \frac{[\mathcal B]F}{p^{2\nu+r_\lambda}}\equiv
 \begin{cases}
 z(2z-1)(1-2b)/4,&i>0,\\
 z(-1+2zu)/8,&i=0,\ p=3,\\
 z\big(A_p-1+(2z-1)u\big)/8,&i=0,\ p\ge5
 \end{cases}
 \pmod p.
\]
The two pair residues have product $(1-2b)/2$ for $i>0$
and $u/4$ for $i=0$, by the preceding pair calculation.
At $i>0$ taking the difference in the first marked digit leaves
the short terms from the lower and complementary factorials.
Their signed coefficients are $b$ and $-(1-b)$, respectively.
The two remaining differences each have the same step sign within
each factorial, hence give the factor $2!$ after normalisation.
The three marked signs average with factor $1/8$ after the two
rows are combined. Thus $\ell_{\mathcal B}=(2b-1)/4$ modulo $p$.

At $i=0$ only the first row at zero remains, with averaging factor
$1/8$ from the terminal and two marked signs. At $p=3$ the short
terms vanish at the target precision and \eqref{wel:lead} gives
$8\ell_{\mathcal B}=-1$ modulo $p$. For $p\ge5$, the short terms instead
contribute $-2(ab+(1-a)(1-b))=-1-u$ to $8\ell_{\mathcal B}$.
The unique nonzero complete lower or complementary block contributes
$A_p$. To verify this last assertion, for $y\in p\ZZ$ one has
\[
 \sum_{\substack{1\le h\le p^m\\p\nmid h}}(y+h)^{-2}
                    \equiv p^m A_p\pmod {p^{m+1}} .
\]
Increasing $y$ by $p$ changes the sum by a multiple of $p^{m+1}$
by subtracting the first block of $p$ terms from the new last block
and using $\sum_{h=1}^{p-1}h^{-3}=0$ modulo $p$.
At $y=0$ lift residues at level $l\ge1$ to level $l+1$.
Modulo $p^{l+2}$ the inverse-square sum is multiplied by $p$.
The linear correction vanishes by the same inverse-cube sum and
$p\mid\sum_{a=0}^{p-1}a$. The quadratic correction vanishes by
$p\mid\sum_{a=0}^{p-1}a^2$, and higher terms vanish by degree.
This proves the congruence by induction.
In the mixed expansion of $G$ with two differences the terms
with $A=1$ have an inverse-cube sum divisible by $p^m$.
The terms with $A\ge2$ gain at least two digits over the weak
estimate because $A-\lfloor A/(p-1)\rfloor\ge2$.
The leading term has sign minus, cancelled by the subtraction of
the factorial logarithm. This proves the claim.

The displayed residues are independent of all unmarked digits.
Varying $a,b$ gives the two signs of $u$. The three stated
conditions are exactly those for every allowed residue to vanish.
\end{proof}
\subsection{A tie that depends on the unit part}
Even the exact formulas at small and large powers together do not
justify interpolation by the minimum of their two affine functions.

\begin{example}\label{wel:tie}
Let $p=3,c=1,s=3$ and $\lambda=(1,1,1)$. Then
$\mathcal B=\{1,2,3,4\}$, $r_\lambda=2$ and $d=6$. At $\nu=4$,
\[
             m_\lambda(81,1)=10,\qquad
             m_\lambda(162,1)=11 .
\]
\end{example}
\begin{proof}
The lower bound is ten. An excessive digit forces valuation
at least $r_\lambda+e-1>11$. Equal inner digits give zero by
the nontrivial sign at every inner position. By translation
we can therefore use $(0,1)$ at all three positions and vary only
$a,b\in\{0,1\}$. The complete computation is given by the
following integer formula, with $x$ running from $0$ to $7$,
$u=\sum_{j=0}^2 3^j x_j$ for binary digits $x_j$ and
$v=13-u$.
\[
 \sum_x(-1)^{x_0+x_1+x_2}
 \left[
 \left(\binom{121}{a+3u+81b}\binom{13}{v}\right)^e
 -
 \left(\binom{40}{a+3u}\binom{40}{v+27b}\right)^e
 \right].
\]
Dividing by $3^{10}$ and reducing modulo $9$ gives, with rows
$a=0,1$ and columns $b=0,1$,
\[
 e=81:\quad \begin{pmatrix}1&8\\1&8\end{pmatrix},
 \qquad
 e=162:\quad\begin{pmatrix}3&6\\3&6\end{pmatrix}.
\]
Each matrix is obtained by computing the powers modulo $3^{12}$
before the division. The minima follow directly.
\end{proof}

\subsection{Recovering the exact lattice in every remaining case}
There is a finite alternative to a closed expression for the
individual exponents. It uses the module generated at a given stage,
so paths with distinct digits need not be enumerated.

\begin{theorem}[Finite module rule]\label{wel:module}
For any $0\le c<p$, $e\ge1$ and each $k\ge1$, one can compute
$\min(k,m_\lambda(e,c))$ in a number of bit operations polynomial
in $p,s,k,\log(1+e)$. Thus the full lattice, including any missing
character summands, is determined by a terminating calculation.
For every $e$, formulas \eqref{vten:lattice} and
\eqref{vten:formula} hold with $D_\lambda$ replaced by the computed
$m_\lambda(e,c)$, with $p^\infty\ZZ_p=0$.
\end{theorem}
\begin{proof}
Work modulo $p^k$. By \cref{restricted9}, at power one the
functions $U_d$ have polynomial representatives of degree bounded
by a polynomial in $p,k$. Here are details on the effective bound.
The displayed sum there uses indices $r<2k$. Compute each $E_r$
by polynomial differencing in the binomial basis, multiplying by
$R$ and taking a discrete antiderivative with zero value at zero.
The binomial coefficients can be found from values at the integers
up to the degree by forward differences. Their conversion to ordinary
coefficients needs at most $v_p((2kp)!)$ extra digits, and the
integral values for all $r$ may be computed first by the product
recursion, without repeated divisions. This uses polynomially
many operations on integers of polynomial bit length. The reciprocal
of the complete-block series, which is one modulo $p$, requires
only $k$ terms of a geometric expansion. The short factors are
handled in the same manner after dividing out unit constants.
To raise a resulting polynomial $C+pV$ to the $e$-th power it
suffices to keep powers of $pV$ of index below $k$, using binary
powering for scalar coefficients and $O(k)$ binomial coefficients.
This also works for $C=0$. Let $D$ bound the degrees of the
resulting representatives of all $U_d$ at exponent $e$.

Use the \emph{undivided} operators of Step 1 in the proof of
\cref{vten:char}. All states can be represented in the free module
of polynomials in four variables of total degree at most $k+2D$
over $\ZZ/p^k$. Indeed the affine shifts place $p^j$ in every
coefficient of degree $j$, so the shifted polynomials can be
truncated below degree $k$ before multiplying by the outside
factors. This argument takes place in ordinary coefficients,
avoiding any division of polynomial functions modulo $p^k$.

Start with the span of the $p$ initial states for the chosen
$q_0$. At step $i$ sum the images of the previous submodule
under the $p^2$ transition matrices for the sign $\epsilon_i$.
Linearity proves by induction that the resulting submodule is
exactly the span of the states of all prefixes. At the last step
take the sum of the images under all $p$ endpoint functionals.
This ideal is generated by all $S_\lambda$ modulo $p^k$.
At every step the number of generators can be reduced to the
ambient rank by pivoting on a coefficient of least valuation,
multiplying by a unit to put it in the form $p^h$, and clearing
that coordinate from all other generators by column operations.
Repeat on the remaining coordinates. This works over the finite
local ring even for a nonunit pivot, since it divides every other
entry in that coordinate. The ambient rank is at most
$\binom{k+2D+4}{4}$. The stated polynomial bound follows.

For termination even if a coefficient vanishes identically, set
$N=c(p^{s+2}-1)/(p-1)$ and $k=s+2+2eN$. Each product in an
array is bounded by $2^{2eN}$ as an ordinary integer, whence
$|S_\lambda|\le2^{s+1+2eN}<p^k$. Zero modulo that power forces
actual zero. One may instead increase the precision progressively
until the first nonzero ideal is reached or this cutoff is attained.
The cutoff can be large. The polynomial complexity assertion
concerns a prescribed precision and one character. The full list
may have $2^s$ entries. Finally translation invariance and the
integral Walsh projections give the asserted diagonal and
weighted formulas, exactly as in \cref{vten:char}.
\end{proof}

\begin{proof}[Proof of \cref{dig:B}]
The diagonal description and the algorithm including a termination
bound are proved in \cref{wel:module}. The gap estimate of
\cref{vten:gapbound} yields the small-power formula, since every
internal gap has length at least one. For large powers apply
\cref{wel:main}. For two runs the same theorem gives the second
range at positive $\nu$ away from the tie, and \cref{vten:char}
handles $\nu=0$. At the tie use \cref{wel:tiecriterion}.
Finally \cref{wel:tie} computes the two different minima for $\nu=4$.
\end{proof}

\section{The ternary square and a sharp valuation count}\label{ternary9}
Throughout this section $p=3$, $c=1$, $e=2$. A digit two forces a borrow in the one-digit formula. We count its occurrences, including at the ends, by $B$. A pair of twos counts twice. The lower bound of \cref{C9} follows from \cref{borrow9}. To track equality, divide the initial state by an extra $3$ when $a=2$, and each transfer by an extra $3$ for each two in its pair. For $b=2$ the sum vanishes. These rescaled operators are integral by the proof of \cref{borrow9}.

\subsection{The small transition table}
For a polynomial $h$ put $\dif h=h(Z)-h(Z')$. Define three states over $\FF_3$ by
\[
      L_0=\dif(-y),\qquad L_1=\dif(-x+y),\qquad
      H=\dif\big((x-y)^2\big).
\]
They retain a scalar sign. The zero state is absorbing. In increasing order of the initial digit, the starting states are $L_0,L_1,H$. With $\widehat T$ denoting the rescaled operator, its table modulo three is
\begin{equation}\label{table9}
\begin{array}{c|rrrrrr}
   &00&01&02&11&12&22\\ \hline
 L_0&-L_0&-L_1&H&-L_0&-H&0\\
 L_1&-L_1&-L_0&-H&-L_1&H&0\\
 H&-L_1&L_0&0&0&H&0
\end{array}
\end{equation}
The outputs at $b=0,1$ are $(0,-1)$ for $L_0$, $(-1,0)$ for $L_1$ and $(1,0)$ for $H$.

\begin{proof}
Here $Q(j)/Q(0)=1+9(j^2+j)/2$. In the proof of \cref{restricted9} the terms $r\ge2$ vanish modulo $9$ in ordinary coefficients. For $r=2$ use $4-v_3(6!)=2$ and for $r\ge3$ use the integral ceiling of $r/2$. Hence
\[
 B_0(x)\equiv 1+\tfrac32(x^3-x)\pmod 9.
\]
The nonconstant part cancels in $B_0(x)/(B_0(y)B_0(x-y))$ modulo $9$, since $x^3-y^3-(x-y)^3=3xy(x-y)$. The short factors now give
\[
 U_0\equiv1-3y,\qquad U_1\equiv1+3(-x+y)\pmod9,\qquad
 U_2/9\equiv(x-y)^2\pmod3.
\]
These identities prove the starting rule.

For $d,f\in\{0,1\}$ write $z_d=(1,d)$ and $l_0=-y$, $l_1=-x+y$. Substituting an input $\dif h$ and expanding the shifts to first order gives the output
\[
 \dif\left((\nabla h(z_d)+\nabla h(z_f))\cdot Z
             +(h(z_d)-h(z_f))(l_d-l_f)\right).
\]
For $h=(x-y)^2$ the gradients at $z_0,z_1$ are $(2,-2)$ and $(0,0)$. They give $-L_1,L_0,0$ at $00,01,11$. The two linear inputs give the first two rows in these columns. For a single two, $\widehat T_{d2}\dif h=(h(z_2)-h(z_d))H$ with $d=0,1$. For two twos the numerator is divisible by $3^4$ before division by $3^3$. Finally evaluate at the two points of \eqref{end9}. This gives the complete signed table.
\end{proof}

\subsection{Counting all sharp cases}
The following diagram combines the two nonzero linear states as
$L$ and omits transitions to zero. Each arrow carries the number
of unordered pairs with the indicated transition, weighted by a
factor $u$ for each occurrence of the digit two.
\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,
 state/.style={draw=black!70,circle,minimum size=8mm,fill=black!3}]
\node[state] (l) at (0,0) {$L$};
\node[state] (h) at (5,0) {$H$};
\draw[->] (l) to[bend left=22] node[above] {$2u$} (h);
\draw[->] (h) to[bend left=22] node[below] {$2$} (l);
\draw[->] (l) to[out=145,in=215,looseness=6] node[left] {$3$} (l);
\draw[->] (h) to[out=35,in=-35,looseness=6] node[right] {$u$} (h);
\end{tikzpicture}
\end{center}
Each live state has exactly one successful terminal digit. A linear state has three transitions to a linear state and two to $H$, the latter each costing one two. From $H$ there are two transitions to linear states and one to $H$ costing one two. The initial weights are $2,u$. Thus the polynomial $A_s(u)$ counting equality is precisely the matrix expression in \cref{C9}. Equivalently
\begin{equation}\label{sharp9}
 \sum_{s\ge0} A_s(u)t^s
             =\frac{2+u+ut}{1-(3+u)t-ut^2}.
\end{equation}
For example $A_2=18+26u+10u^2+u^3$. The total number of sharp configurations starts $3,13,55,233,987$. The number of possible configurations before imposing any condition is $9\cdot6^s$.

\begin{proof}[Asymptotics in \cref{C9}]
For $j=0$, \eqref{sharp9} gives $2\cdot3^s$. For fixed $j\ge1$ the coefficient of $u^j$ on the right is
\[
 \frac{2(t+t^2)^j}{(1-3t)^{j+1}}+
 \frac{(1+t)(t+t^2)^{j-1}}{(1-3t)^j}.
\]
The pole of highest order gives the term claimed in \cref{C9}, since $t+t^2=4/9$ at $1/3$. This counts the part of $N_j$ with $B=j$. By \cref{borrow9} the only other contributors have $B<j$. Such words have at most $j-1$ inner pairs outside $00,01,11$. They number at most $9\cdot 3^s\sum_{i=0}^{j-1}\binom{s}{i}$, proving the error estimate. The argument is for fixed $j$.
\end{proof}

\subsection{The next layer, including cancellations}
The rational function \eqref{sharp9} counts equality in the refined bound. A word with no two can also have valuation $s+2$ by cancellation. With $v_3(0)=+\infty$, the exact generating function including these words is
\begin{equation}\label{rat9}
 \sum_{s\ge0}N_1(s)t^s=
 \frac{1+t-29t^2+75t^3-105t^4+180t^5-171t^6}
 {(1-3t)^2(1-3t+9t^4)}.
\end{equation}

\begin{proof}[Finite computation for \eqref{rat9}]
Use \cref{finite9} modulo nine and the six unordered pairs. Start at the three states $G_a$ and close under the transitions by breadth-first search, identifying equal coefficient lists. This gives 117 states. For each state $i$, let $w_i$ count the end digits for which the normalised sum lies in $\{3,6\}$ modulo nine. Set $(Mw)_i=\sum_{df}w_{T_{df}i}$, including every one of the six pair choices once. Coalescing states with the same output count and successor classes until stable gives 17 classes. This preserves $M^nw$ by induction. The check in \file{krylov.py} verifies the vector equality
\[
    (M^7-9M^6+27M^5-27M^4+9M^3-54M^2+81M)w=0 .
\]
Summing the initial coordinates of $M^sw$ for $s=0,\ldots,6$ gives
$1,10,34,138,480,1656,5652$. Applying every power of $M$ to the vector identity gives a recurrence for all subsequent terms. Multiplication of the series by the denominator now gives the numerator of \eqref{rat9}. The vector identity on all states certifies the recurrence beyond the initial values.
\end{proof}

\begin{example}[A long word]\label{extra:aux3}
For $10^{30}+17$ repeated inner pairs $01$ and $a=0$, the normalised sum is $16$ modulo $27$ for $b=0$ and $24$ modulo $27$ for $b=1$. The entire state modulo $27$ repeats with period $18$ after two pairs. The code skips only after equality of state coefficients. The long calculation uses the proven transition. Direct integer comparisons are confined to short words.
\end{example}

\section*{Open question}
\begin{question}
For three or more minus runs and powers outside the explicit
ranges in \cref{dig:B}, can the least valuation be expressed in
terms of the gaps and a bounded number of digits of the unit
$e/p^\nu$? The finite rule of \cref{wel:module} does not give a
bound on this number independent of the size of $e$.
\end{question}

\small
\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883827}{10.5281/zenodo.25883827}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
The small
calculation in \cref{wel:tie} can be checked with the displayed
integer formula alone. The rational function in \eqref{rat9}
uses the separate finite computation specified there.

\subsection{Direct checks of digit multiplicities}
The counts retain all choices at positions with equal digits.
\begin{computation}\label{comp:vz8}
For $p=3,5,7,11,13$ and $1\le s\le7,4,3,2,2$, respectively,
all $7\,444\,664$ choices of outer digits and sequences of unordered
pairs satisfy \eqref{eq:VZ8}. Exactly $85\,406$ attain the bound.
\end{computation}

The archived enumeration used unit parts of binomials with
explicit binary swap masks, including $389\,266\,028$ indexed
differences. The independent integer check groups all ordered
word pairs by unordered digits, multiplying by two per equal
pair. Run \file{symmetry.py} with \file{symmetry.csv} and
\file{symmetry.cpp} in the same folder. It calls a C++17 compiler
(\file{g++}) and compares the counts and index-weighted residue
sums with the archived table. The script \file{leading.py}
recovers these statistics from \cref{thm:digit8} and tests
$10\,750$ further inputs with varying upper digits and powers.

\subsection{Characters and higher digits}
Run each Python script using Python 3.11 or later with assertions
enabled. Keep \file{digits.py} and \file{fsm.py} on the import
path. The following list distinguishes the independent tests from
computations using the finite representation.
\begin{itemize}
\item \file{verify_vz10.py} checks $2\,668\,418$ character
values and enumerates the possible nonempty subsets of choices
through $s=4$.
\item \file{weighted_check.py} evaluates $2\,822\,908$ character
values by integer arithmetic and tests $104$ additional binary
witnesses at high powers. The cases include $p=3$, $s=6$,
$\nu=25$ and $n=6$, for which the exceptional correction at
$i=0$ is two.
\item \file{weighted_ties.py} tests the boundary residues in
\cref{wel:tiecriterion} for $p=3,5,7$ and checks $A_p=1$ for
$p=59,97$.
\item \file{weighted_module.py} computes the two ideals of
\cref{wel:tie} modulo $3^{12}$ from polynomial generators. It
also compares $24$ small-power ideals at precision $3^5$.
\item \file{digits.py} implements the fixed-precision operator
and the long-word example. The scripts \file{weighted_sharp.py}
and \file{ternary.py} check borrow corrections and the ternary
states. For the recurrence certificate run \file{krylov.py}
with SymPy installed. It uses \file{fsm.py} to generate the
state graph.
\end{itemize}

\section*{Provenance and verification}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting, source comparison and computational checks. The arguments
are presented for mathematical verification.

\end{document}